\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.85in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Two questions of R. Israel on divisibility of power sums},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\title{Two questions of R. Israel on divisibility of power sums}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We answer two questions asked by Robert Israel in the OEIS. In 2025 he asked whether $1$ is the only term of A045590 (the $k$ with $k\mid 5^k+4^k$) that is not divisible by $3$: it is. In 2017 he asked whether $1$ is the only term of A057490 (the $k$ with $k\mid 2^k+3^k+\dots+8^k$) that is not divisible by $5$ or $7$: it is not, as $k=12317783=53\cdot232411$ is a term. Both statements are formally verified in Lean~4.
\end{abstract}

\section*{A045590}
The sequence A045590~\cite{a045590} consists of the $k\ge1$ with $k\mid 5^k+4^k$. In 2025 R.~Israel added the comment ``Is 1 the only term not divisible by 3?''. The answer follows from the usual smallest-prime-factor argument.

\begin{theorem}
Let $a,b\ge1$ be coprime and let $k>1$ divide $a^k+b^k$. Then the least prime factor $p$ of $k$ divides $a+b$. Consequently, if $a+b$ is a power of a prime $q$, then $q\mid k$. In particular, every term $k>1$ of A045590 is divisible by $3$.
\end{theorem}

\begin{proof}
If $p\mid b$ then $p\mid a^k$, contradicting $\gcd(a,b)=1$. So $r=ab^{-1}$ is defined in $\mathbb{F}_p$, and $r^k=-1$, whence $r\ne0$ and $r^{2k}=1$. The order of $r$ divides $2k$ and $p-1$. Every prime factor of $p-1$ is smaller than $p$, so it does not divide $k$. Hence the order of $r$ divides $2$, that is, $r=\pm1$. If $r=-1$ then $p\mid a+b$. If $r=1$ then $1=r^k=-1$, so $p=2$, and $a\equiv b\pmod 2$ again gives $p\mid a+b$. The other two assertions are immediate; for A045590 one has $a+b=3^2$.
\end{proof}

\section*{A057490}
Put $S(k)=2^k+3^k+\dots+8^k$. The sequence A057490~\cite{a057490} consists of the $k\ge1$ with $k\mid S(k)$. In 2017 R.~Israel added the comment ``Is 1 the only term not divisible by 5 or 7?''.

\begin{theorem}
$k=12317783=53\cdot232411$ divides $S(k)$. Since $k$ is divisible by neither $5$ nor $7$, the answer to the question is negative.
\end{theorem}

\begin{proof}
Let $p=53$ and $q=232411$; both are prime. By Fermat's theorem $a^{pq}=(a^p)^q\equiv a^p\pmod q$ and $a^{pq}=(a^q)^p\equiv a^q\pmod p$ for every integer $a$. Hence $S(pq)\equiv S(p)\pmod q$ and $S(pq)\equiv S(q)\pmod p$. Now $S(53)\equiv0\pmod{232411}$. Moreover $q\equiv23\pmod{52}$, so $S(q)\equiv S(23)\equiv0\pmod{53}$. Both congruences are finite computations.
\end{proof}

\section*{Computations}
The following statements rest on computer searches and are not part of the formal verification. We tested every $k$ in the stated range by modular exponentiation in 64-bit arithmetic; the program is \path{Search/power_sum_divisors.c} in the repository cited below. A search over all $k\le 2.1\times10^9$ coprime to $35$ found only the terms $1$, $12317783$ and $206384837=139\cdot151\cdot9833$ of A057490; thus, according to this search, $12317783$ is the smallest counterexample. A related question of Israel in A057283~\cite{a057283} (the $k$ with $k\mid 3^k+4^k+\dots+10^k$) asks whether all terms except $1$ are divisible by $2$ or $13$. We found no counterexample with $k\le 2.5\times10^9$, and this question remains open.

\section*{Formal verification}
Theorem~1 and Theorem~2 are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, as \path{A045590.minFac_dvd_add}, \path{A045590.prime_dvd_of_add_eq_pow}, \path{A045590.three_dvd} and \path{A057490.term_12317783}, \path{A057490.exists_other} in the files \path{Proofs/A045590.lean} and \path{Proofs/A057490.lean} of
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{0f6b53c9a07da680201bd7393d136d1588a9defc}
\end{center}
The only axioms used are \path{propext}, \path{Classical.choice} and \path{Quot.sound}. The divisibility $12317783\mid S(12317783)$ is checked by the Lean kernel directly.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}